\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,tikz,xcolor}
\PassOptionsToPackage{colorlinks=true,citecolor=blue!50!black,linkcolor=blue!50!black,urlcolor=blue!50!black}{hyperref}
\usepackage{orcidlink}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\Hb}{H_{\cb}}
\newcommand{\Hc}{H_{\mathrm c}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\title[Bounded cohomology of $\SL_n$ in degree four]{Continuous bounded cohomology of $\SL_n(\R)$ and $\SL_n(\C)$ in degree four}
\author[Ivan Pavlov]{Ivan Pavlov\,\orcidlink{0009-0007-8035-9871}}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
We prove that the comparison map $\Hb^4(\SL_n(\F))\to\Hc^4(\SL_n(\F))$ with trivial real coefficients is an isomorphism for $\F=\R$ or $\C$ and all $n\ge2$, and that $\Hb^4(\GL_n(\F))=0$. Both spaces for $\SL_n(\F)$ vanish except when $\F=\R$ and $n=4$, where they are one-dimensional and spanned by the Euler class. The essential case $\SL_3(\R)$ is proved via alternating measurable and bounded double complexes on the projective plane; the complex and higher-rank cases follow by the same projective method.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Monod asked in \cite[Problem A]{MonICM} whether the comparison map
$\Hb^*(G)\to\Hc^*(G)$ is an isomorphism for every connected semisimple Lie
group $G$ with finite center. Kupers--Rudenko--Sierra \cite{KRS} showed that
this fails in general: injectivity fails for $\SL_3(\C)$ in degree five. Here
we show that in degree four the answer is affirmative for all real and complex
special linear groups, using the projective action of \cite[\S 2]{KRS}. Our
ordinary calculation for $\SL_3(\R)$ is the real analogue of part of
\cite[Fig.~2]{KRS}. Throughout the paper, all cohomology has trivial real
coefficients, with no passage to reduced cohomology.

\begin{theorem}\label{main}
For $G=\SL_3(\R)$, the comparison map in degree four is an isomorphism
between zero spaces.
\end{theorem}

\begin{theorem}\label{general}
Let $\F=\R$ or $\C$ and let $n\ge2$. The comparison map
$\Hb^4(\SL_n(\F))\to\Hc^4(\SL_n(\F))$ is an isomorphism. Both spaces are zero
unless $\F=\R$ and $n=4$, in which case both are one-dimensional and spanned
by the Euler class. Moreover $\Hb^4(\GL_n(\F))=0$.
\end{theorem}

Table~2 of Blatz's dissertation \cite{Blatz} (see also \cite[\S 2.5]{Blatz}
for a survey of the comparison problem) lists degree four for $\SL_n(\R)$ and
$\SL_n(\C)$, $n\ge3$, as known only up to rank reduction; Monod's stability
theorem \cite{Stable}, in the form \cite[Theorem~2.3.1]{Blatz}, reduces
vanishing for $n\ge6$ to vanishing for $\GL_4(\F)$. Our argument gives a
direct deduction of both theorems from the projective double-complex methods
of \cite{Stable,MonInf,GCQ,KRS} together with the rank-one degree-four
vanishing theorems of Hartnick--Ott \cite{HO} (for $\mathrm{PSL}_2(\R)$) and
Bucher--Savini \cite[Theorem~5]{BS} (for $\mathrm{PSL}_2(\C)$).

Theorem~\ref{main} is the core case and is proved in
Sections~\ref{sec:double} and \ref{sec:sl3r}. Let $G=\SL_3(\R)$ act on
$X=\PP^2(\R)$ with its smooth measure class, and for $s=0,\infty$ consider
the alternating cochain complex
\[
 C_s^p=L^s_{\alt}(X^{p+1})^G,\qquad
 (df)(x_0,\ldots,x_{p+1})
 =\sum_{i=0}^{p+1}(-1)^i f(x_0,\ldots,\widehat{x_i},\ldots,x_{p+1}),
\]
where $L^0$ denotes finite measurable functions modulo null sets. The proof
of Theorem~\ref{main} rests on two properties:
\begin{enumerate}
\item $\Hb^4(G)$ is a quotient of $H^4(C_\infty^\bullet)$ (which requires a
stabilizer computation because the point stabilizer is nonamenable); and
\item in the measurable complex, $H^4(C_0^\bullet)=0$ and $C_0^3=0$, so every
measurable alternating cocycle on five projective points vanishes almost
everywhere.
\end{enumerate}
Although a cochain inclusion does not in general induce an injection on
cohomology, the vanishing $C_0^3=0$ eliminates degree-three primitives
altogether, so the second property kills all bounded four-cocycles directly
at the cochain level. Working on $\PP^2(\R)$ rather than the complete flag
manifold avoids moduli on generic quadruples (as in \cite{BS} or the
symplectic projective model \cite{GCQ}), at the price of a nonamenable point
stabilizer handled on the bounded side by \cite{HO} and on the ordinary side
by the component group of $\GL_2(\R)$. In degree five, $C_0^4$ is nonzero
(five projective points have moduli), so this cochain-inclusion mechanism
stops at degree four, compatibly with the failure of injectivity in
\cite{KRS}. In Section~\ref{sec:general}, the same projective framework
yields $\Hb^4(\SL_3(\C))=0$ and an elementary inductive bound in rank
$n\ge4$, from which Theorem~\ref{general} follows. Appendix~\ref{app:stabilizers}
gives a second, self-contained van Est verification of the real stabilizer
computations needed in Section~\ref{sec:sl3r}.

\section{The projective double complexes}\label{sec:double}

Let $G$ be a Lie group acting smoothly on a manifold $X$ (endowed with its
smooth measure class), and set $C_s^p=L^s_{\alt}(X^{p+1})^G$ for $s=0,\infty$.
For $p,q\ge 0$ define the double complex
\[
 B_s^{p,q}=L^s_{\alt X}(G^{q+1}\times X^{p+1})^G,
 \qquad D=d_X+(-1)^p d_G,
\]
where both $d_X$ and $d_G$ are alternating deletion differentials, the
alternation condition is imposed only in the $X$-variables, and invariants are
taken in the space of equivalence classes under the diagonal left $G$-action.

\begin{proposition}\label{prop:ss}
For $s=0$ and $s=\infty$, the total cohomology of $B_s^{\bullet,\bullet}$ is
canonically isomorphic to $\Hc^*(G)$ and $\Hb^*(G)$, respectively. In the
associated first-quadrant vertical-first spectral sequence $E_r^{p,q}$
(with differentials $d_r$ of bidegree $(r,1-r)$), one has
\[
 E_1^{p,0}=C_s^p,\qquad E_2^{p,0}=H^p(C_s^\bullet).
\]
Moreover, if $X^{p+1}$ contains a conull open $G$-orbit with ordered
stabilizer $K_p$, then $E_1^{p,q}$ is isomorphic to the sign summand for
$S_{p+1}$ acting on $\Hc^q(K_p)$ (for $s=0$) or $\Hb^q(K_p)$ (for $s=\infty$).
\end{proposition}

\begin{proof}
To identify the total cohomology, augment each horizontal row at $p=-1$ by
$L^s(G^{q+1})^G$. The diffeomorphism
\[
 (g_0,\ldots,g_q;\mathbf x)\longmapsto
 (g_0,g_0^{-1}g_1,\ldots,g_0^{-1}g_q;g_0^{-1}\mathbf x)
\]
preserves measure classes and turns the diagonal $G$-action into left
translation on the first factor alone; by Fubini and translation invariance,
taking $G$-invariants simply drops $g_0$. Given a cocycle $F$ in the
resulting $q$-th row, fix a Borel representative so that every slice obtained
by inserting an extra first projective point $y\in X$ is measurable. Applying
Fubini to the cocycle identity, the finite set of permutations $S_{p+1}$, and
(when $s=\infty$) the essential bound yields a conull set of $y\in X$ for
which this slice is an alternating primitive in $L^s$. For $p=0$ the
primitive lies in the augmentation, and the augmentation is injective. Every
augmented row is therefore exact, so the total complexes of
$B_0^{\bullet,\bullet}$ and $B_\infty^{\bullet,\bullet}$ compute $\Hc^*(G)$
and $\Hb^*(G)$, respectively, by the measurable models of
\cite{AM,MonBook,KRS}.

In the vertical-first spectral sequence, the zeroth row satisfies
$E_1^{p,0}=C_s^p$ and hence $E_2^{p,0}=H^p(C_s^\bullet)$. If $X^{p+1}$ has a
conull open $G$-orbit $G/K_p$, measurable or bounded induction
\cite{Moore,MonBook,MonInf,KRS} identifies the vertical cohomology before
alternation with $\Hc^q(K_p)$ (using \cite[Theorem~A]{AM} to pass from
measurable to continuous cohomology with real coefficients) or $\Hb^q(K_p)$.
Because the normalized alternator in $X^{p+1}$ is a cochain projection
commuting with $d_G$, taking its image commutes with vertical cohomology and
isolates the sign summand for $S_{p+1}$.
\end{proof}

\begin{lemma}\label{lem:naturality}
Suppose $X^{p+1}$ and $X^{r+1}$ have conull open $G$-orbits with chosen base
tuples and ordered stabilizers $H$ and $K$. If a face map or permutation
sends the base tuple in $X^{p+1}$ to $a$ times the base tuple in $X^{r+1}$
(so that $a^{-1}Ha\subset K$), then the induced map on vertical cohomology
corresponds under Proposition~\ref{prop:ss} to pullback along the conjugation
homomorphism $H\to K$, $h\mapsto a^{-1}ha$.
\end{lemma}

\begin{proof}
Realize the cohomology of a closed stabilizer $K<G$ via the ambient
homogeneous complex $L^s(G^{\bullet+1})^K$. The induction isomorphism
$L^s(G^{q+1})^K\xrightarrow{\,\cong\,}L^s(G^{q+1}\times G/K)^G$ is given by
\[
 \varphi\longmapsto
 \big[(\mathbf g,xK)\longmapsto\varphi(x^{-1}\mathbf g)\big],
\]
interpreted either on pointwise invariant representatives or via coset
inversion $zK\mapsto Kz^{-1}$ in the quotient coordinates
$(Kg_0,g_0^{-1}g_1,\ldots,g_0^{-1}g_q)$, where local product charts preserve
the relevant measure classes. Under this identification, pullback along $xH\mapsto xaK$ becomes
$\varphi(\mathbf g)\mapsto\varphi(a^{-1}\mathbf g)$, which is the ambient
model for restriction with conjugation \cite[\S 4]{MonInf},
\cite[\S 4]{GCQ}, \cite[Ch.~7, 10]{MonBook}: right translation by $a$ on
$L^s(G^{\bullet+1})^H$ induces the identity on cohomology (in the bounded
setting, because it extends $\mathrm{id}_\R$ on the strong relatively
injective resolution $L^\infty(G^{\bullet+1})$ of $\R$). In particular, no
evaluation of a measurable cochain on a null subgroup is needed.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{sec:sl3r}

Throughout this section we set $G=\SL_3(\R)$ and $X=\PP^2(\R)$. Since every
nonzero real number has a unique real cube root, the natural map
$G\to\PGL_3(\R)$ is an isomorphism. Take as base tuples the initial segments
of the standard projective frame $([e_1],[e_2],[e_3],[e_1+e_2+e_3])$. Up to
four points, each tuple lies in a single conull open $G$-orbit: three
non-collinear lines give a basis up to scaling, and a fourth point off the
sides of the coordinate triangle fixes the relative scales. In particular,
all permutations of a frame are realized in $G$, and any $G$-invariant
measurable function on a conull transitive orbit is almost everywhere
constant, so alternation forces
\begin{equation}\label{eq:vanish-low}
 C_s^1=C_s^2=C_s^3=0 \qquad (s=0,\infty).
\end{equation}
The ordered stabilizers $K_p$ for $0\le p\le 3$ are listed below, where the
two vector groups are the unipotent radicals:
\[
\begin{array}{ccl}
\toprule
p & \text{points} & K_p \\
\midrule
0&1& Q=\R^2\rtimes\GL_2(\R)\quad
   \text{with Levi }B\mapsto\operatorname{diag}((\det B)^{-1},B)\\
1&2& L=\R^2\rtimes T\quad
   \text{with unipotent entries }(1,3),(2,3)\\
2&3& T=\{\operatorname{diag}(a_1,a_2,a_3):\prod a_i=1\}\\
3&4& \{1\}.\\
\bottomrule
\end{array}
\]
In total degree four of either vertical-first spectral sequence from
Proposition~\ref{prop:ss}, no information about positive rows $q\ge1$ for
$p\ge4$ is ever required.

\begin{proposition}\label{prop:sl3r-bounded}
For $G=\SL_3(\R)$, the group $\Hb^4(G)$ is a quotient of $H^4(C_\infty^\bullet)$.
\end{proposition}

\begin{proof}
Consider the bounded spectral sequence ($s=\infty$) of
Proposition~\ref{prop:ss}. Since $L$, $T$, and $\{1\}$ are amenable,
$E_1^{1,3}=E_1^{2,2}=E_1^{3,1}=0$. For the point stabilizer $Q$, quotienting
by the amenable normal subgroup $\R^2\rtimes\R^\times$ and restricting to the
index-two subgroup $\mathrm{PSL}_2(\R)<\PGL_2(\R)$ via transfer yields
\[
 \Hb^4(Q)\cong\Hb^4(\PGL_2(\R))\hookrightarrow\Hb^4(\mathrm{PSL}_2(\R))=0,
\]
where the final vanishing is Hartnick--Ott \cite{HO}. Thus $E_1^{0,4}=0$, so
on the diagonal $p+q=4$ only the term $(4,0)$ can survive. Because all
outgoing differentials from $(4,0)$ vanish for $r\ge2$, $\Hb^4(G)\cong
E_\infty^{4,0}$ is a quotient of $E_2^{4,0}=H^4(C_\infty^\bullet)$.
\end{proof}

We now turn to the measurable spectral sequence ($s=0$). The continuous
cohomology of the stabilizers $Q$ and $L$ reduces to their Levi factors by a
central dilation argument.

\begin{lemma}\label{lem:levi}
For both $Q=U_Q\rtimes\GL_2(\R)$ and $L=U_L\rtimes T$, inflation from the
Levi factor $M$ (and hence, by the semidirect splitting, restriction to $M$)
induces an isomorphism $\Hc^*(UM)\cong\Hc^*(M)$. Consequently,
\[
 \Hc^*(Q)\cong\Hc^*(\GL_2(\R))\cong\Lambda(t), \qquad
 \Hc^*(L)\cong\Hc^*(T)\cong\Lambda(u_1,u_2),
\]
where $\deg t=1$ and $u_i=\log|a_i|$ on $T$ satisfy $u_1+u_2+u_3=0$.
\end{lemma}

\begin{proof}
We follow the method used for minimal parabolics in
\cite[Proposition~3.1]{MonInf}. For a vector radical $U$, the van Est
isomorphism gives $\Hc^j(U)\cong\Lambda^j U^*$ \cite[III \S 7.3]{Gui}, which
is finite-dimensional and hence Hausdorff \cite[IX \S 3]{BW}. Blanc's
continuous Hochschild--Serre spectral sequence \cite[Theorem~9.1]{Blanc}
therefore takes the form
\[
 \Hc^i(M;\Lambda^j U^*)\Longrightarrow\Hc^{i+j}(UM).
\]
Fix $t>1$ and take $z=\operatorname{diag}(t^2,t^{-1},t^{-1})$ for $Q$ and
$z=\operatorname{diag}(t,t,t^{-2})$ for $L$. In each case $z$ is central in
$M$ and conjugates $U$ by the scalar $t^3$, so it acts on $\Lambda^j U^*$ by
$t^{-3j}\ne1$ for all $j>0$. Since inner automorphisms act trivially on group
cohomology \cite[I \S 7]{Gui}, this scalar also acts as the identity on
$\Hc^i(M;\Lambda^j U^*)$, forcing all rows with $j>0$ to vanish. Hence the
edge map (inflation) is an isomorphism, with restriction as its inverse. (See
Appendix~\ref{app:stabilizers} for an independent van Est proof.)

For $M=\GL_2(\R)$, the identity component is $\R_{>0}\times\SL_2(\R)$, whose
continuous cohomology is $\Lambda(t)\otimes(\R\oplus\R\omega_2)$ with $t$ the
log-determinant character in degree one and $\omega_2$ the hyperbolic area
class in degree two. Conjugation by $\operatorname{diag}(-1,1)$ fixes $t$ and
negates $\omega_2$ by reflecting the hyperbolic plane (equivalently, it acts
with determinant $-1$ on the two-dimensional space of trace-free symmetric
$2\times2$ matrices). Passing to invariants under the component group gives
$\Hc^*(\GL_2(\R))\cong\Lambda(t)$, and in particular $\Hc^3(Q)=0$. Finally,
$T$ splits as a direct product of its finite sign subgroup with $\R^2$, so
$\Hc^*(T)\cong\Lambda(u_1,u_2)$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.65cm,y=0.85cm,font=\small]
\draw[->,gray] (-0.5,-0.5)--(5.7,-0.5) node[right]{$p$};
\draw[->,gray] (-0.5,-0.5)--(-0.5,4.5) node[above]{$q$};
\foreach \p in {0,...,5} \node[gray] at (\p,-0.85) {\scriptsize$\p$};
\foreach \q in {0,...,4} \node[gray] at (-0.8,\q) {\scriptsize$\q$};
\node (a00) at (0,0) {$\R$};
\node (a01) at (0,1) {$\R\,t$};
\node (a02) at (0,2) {$0$};
\node (a03) at (0,3) {$0$};
\node (a04) at (0,4) {$0$};
\node (a10) at (1,0) {$0$};
\node (a11) at (1,1) {$\R$};
\node (a12) at (1,2) {$\R$};
\node (a13) at (1,3) {$0$};
\node (a14) at (1,4) {$0$};
\node (a20) at (2,0) {$0$};
\node (a21) at (2,1) {$0$};
\node (a22) at (2,2) {$\R$};
\node (a23) at (2,3) {$0$};
\node (a24) at (2,4) {$0$};
\node (a30) at (3,0) {$0$};
\foreach \q in {1,...,4} \node at (3,\q) {$0$};
\node (a40) at (4,0) {$C_0^4$};
\node (a50) at (5,0) {$C_0^5$};
\foreach \p in {4,5} \foreach \q in {1,...,4} \node[gray] at (\p,\q) {$\cdot$};
\draw[->] (a12)--(a22) node[midway,below]{\scriptsize$\times 3$};
\draw[->] (a40)--(a50) node[midway,above]{\scriptsize$d$};
\draw[->,dashed,gray] (a21)--(a40) node[pos=0.48,below left,inner sep=1.5pt]{\scriptsize$d_2$};
\draw[->,dashed,gray] (a12)--(a40) node[pos=0.48,above right,inner sep=1.5pt]{\scriptsize$d_3$};
\draw[->,dashed,gray] (a03) to[out=-12,in=142] node[pos=0.52,above right,inner sep=1.5pt]{\scriptsize$d_4$} (a40);
\end{tikzpicture}
\caption{The $E_1$-page of the measurable spectral sequence ($s=0$) for
$\SL_3(\R)$ on $\PP^2(\R)$. Positive rows for $p\ge4$ (dotted) do not enter
total degree four; the three potential incoming differentials $d_2,d_3,d_4$
to $(4,0)$ have zero source by $E_2$.}\label{fig:e1-sl3r}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{main}]
First, $\Hc^4(G)=0$: by the van Est isomorphism, $\Hc^4(G)\cong
(\Lambda^4\mathfrak p^*)^{\SO(3)}$, where $\mathfrak p$ is the
five-dimensional space of trace-free real symmetric $3\times3$ matrices.
Hodge duality identifies this space with invariant one-forms on $\mathfrak p$,
which vanish because the only symmetric matrices commuting with $\SO(3)$ are
scalar.

Consider now the measurable spectral sequence ($s=0$) of
Proposition~\ref{prop:ss}, whose $E_1$-page is displayed in
Figure~\ref{fig:e1-sl3r}. After the first page, the only possible incoming
differentials to $(4,0)$ are
\[
 (2,1)\xrightarrow{d_2}(4,0),\qquad
 (1,2)\xrightarrow{d_3}(4,0),\qquad
 (0,3)\xrightarrow{d_4}(4,0),
\]
and no differential leaves $(4,0)$ for $r\ge2$. We check that all three
sources vanish by the second page:
\begin{itemize}
\item At $(0,3)$, Lemma~\ref{lem:levi} gives $E_1^{0,3}=\Hc^3(Q)=0$.
(Keeping the full stabilizer of an unoriented line is essential here.)
\item At $(2,1)$, every permutation in $S_3$ can be represented by a
permutation matrix scaled to determinant one, which acts on
$\Hc^1(T)=\operatorname{span}\{u_1,u_2,u_3\}/(u_1+u_2+u_3)$ by permuting the
$u_i$. This is the standard two-dimensional irreducible representation of
$S_3$ and contains no sign summand, so $E_1^{2,1}=0$.
\item At $(1,2)$, Lemma~\ref{lem:levi} identifies $\Hc^2(L)$ and $\Hc^2(T)$
with the one-dimensional space generated by $u_1\wedge u_2$. Swapping
$[e_1]$ and $[e_2]$ negates $u_1\wedge u_2$, and $S_3$ acts on $\Hc^2(T)$ by
the sign character, so both $E_1^{1,2}$ and $E_1^{2,2}$ are one-dimensional
and spanned by $u_1\wedge u_2$. The three faces of $([e_1],[e_2],[e_3])$ are
$([e_2],[e_3])$, $([e_1],[e_3])$, and $([e_1],[e_2])$. Applying
Lemma~\ref{lem:naturality} (after restricting to the diagonal Levi $T<L$, the
three pullbacks act on $(u_1,u_2)$ by the matrices
$\bigl(\begin{smallmatrix}0&1\\-1&-1\end{smallmatrix}\bigr)$,
$\bigl(\begin{smallmatrix}1&0\\-1&-1\end{smallmatrix}\bigr)$, and
$\bigl(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\bigr)$ of determinants
$1,-1,1$, independent of the choice of transporters since changing a
transporter by an element of $L$ introduces only an inner automorphism), we
obtain
\[
 \boxed{\ d_1^{1,2}(u_1\wedge u_2)
 =u_2\wedge u_3-u_1\wedge u_3+u_1\wedge u_2
 =3u_1\wedge u_2.\ }
\]
Thus $d_1^{1,2}$ is an isomorphism and $E_2^{1,2}=0$.
\end{itemize}
Since no differential enters or leaves $(4,0)$ from the second page onward,
convergence of the spectral sequence to $\Hc^*(G)$ gives
\[
 H^4(C_0^\bullet)=E_2^{4,0}=E_\infty^{4,0}=0.
\]
By \eqref{eq:vanish-low}, $C_0^3=0$, so $\ker(d:C_0^4\to C_0^5)=0$. Because
deleting a coordinate is nonsingular for the product measure class, the
bounded kernel $\ker(d:C_\infty^4\to C_\infty^5)$ is a subspace of
$\ker(d:C_0^4\to C_0^5)$ and therefore vanishes as well. Hence
$H^4(C_\infty^\bullet)=0$, and Proposition~\ref{prop:sl3r-bounded} yields
$\Hb^4(G)=0$.
\end{proof}

Recording what the measurable half of the proof yields on projective
configurations gives the following rigidity statement for six-point
functional equations.

\begin{corollary}\label{cor:config}
Every $\SL_3(\R)$-invariant alternating measurable function $F$ on
$(\PP^2(\R))^5$ satisfying
\[
 \sum_{i=0}^5(-1)^iF(x_0,\ldots,\widehat{x_i},\ldots,x_5)=0
 \qquad\text{for a.e.\ }(x_0,\ldots,x_5)\in(\PP^2(\R))^6
\]
vanishes almost everywhere.
\end{corollary}

\section{Proof of Theorem~\ref{general}}\label{sec:general}

We first treat $\SL_3(\C)$ by the same projective-plane computation, and then
establish an inductive bound for $n\ge4$.

\begin{proposition}\label{prop:sl3c}
We have $\Hb^4(\SL_3(\C))=0$.
\end{proposition}

\begin{proof}
Apply the argument of Section~\ref{sec:sl3r} to $G=\SL_3(\C)$ and
$X=\PP^2(\C)$, noting the following differences. Ordered frames have a single
conull orbit with finite central stabilizer $\mu_3 I_3$, and the torus
$T_\C\cong(S^1)^2\times\R^2$ has a compact direct factor with the same two
independent real log characters $u_1,u_2$. The same positive real dilations
$\operatorname{diag}(t^2,t^{-1},t^{-1})$ and
$\operatorname{diag}(t,t,t^{-2})$ ($t>1$) in the proof of
Lemma~\ref{lem:levi} scale the four-dimensional real vector radicals
$U\cong\C^2$ by $t^3$ and their real duals $U^*$ by $t^{-3}$, so Levi
reduction, the vanishing $E_1^{2,1}=0$, and the isomorphism $d_1^{1,2}$
(giving $E_2^{1,2}=0$) go through unchanged.

On the bounded side, $Q_\C\to\PGL_2(\C)=\mathrm{PSL}_2(\C)$ has amenable
kernel, so $\Hb^4(Q_\C)\cong\Hb^4(\mathrm{PSL}_2(\C))=0$ by
Bucher--Savini \cite[Theorem~5]{BS} (since
$\mathrm{PSL}_2(\C)\cong\mathrm{Isom}^\circ(\mathbb H^3_\R)$), and
$\Hb^4(\SL_3(\C))$ is again a quotient of $H^4(C_\infty^\bullet)$.

On the measurable side, the compact dual of $\SL_3(\C)$ is $\mathrm{SU}(3)$,
and the fibration $S^3\to\mathrm{SU}(3)\to S^5$ gives
$\Hc^3(\SL_3(\C))\cong\R$ and $\Hc^4(\SL_3(\C))=0$. The only new feature in
the spectral sequence is that $E_1^{0,3}=\Hc^3(\GL_2(\C))$ is now
one-dimensional: up to a finite cover, $\GL_2(\C)$ is $\C^\times\times\SL_2(\C)$,
and the compact dual of $\SL_2(\C)$ is $S^3$. However, in total degree three
we have $E_1^{3,0}=C_0^3=0$, $E_1^{2,1}=0$, and $E_2^{1,2}=0$, so convergence
yields
\[
 \dim E_\infty^{0,3}=\dim\Hc^3(\SL_3(\C))=1=\dim E_1^{0,3}.
\]
Because no differential enters $(0,3)$, $E_\infty^{0,3}$ is the common kernel
of all differentials leaving $(0,3)$, and therefore every outgoing
differential---in particular $d_4:E_4^{0,3}\to E_4^{4,0}$---vanishes (agreeing
with \cite[Fig.~2]{KRS}). As in the proof of Theorem~\ref{main}, it follows
that $H^4(C_0^\bullet)=0$, hence $\ker(d:C_\infty^4\to C_\infty^5)=0$ and
$\Hb^4(\SL_3(\C))=0$.
\end{proof}

\begin{proposition}\label{prop:inductive}
Let $\F=\R$ or $\C$, let $n\ge4$, and let $J=\GL_n(\F)$ or $\SL_n(\F)$ act on
$X=\PP^{n-1}(\F)$. Then
\begin{equation}\label{bound}
 \dim\Hb^4(J)\le\dim C_\infty^4+\dim\Hb^4(\GL_{n-1}(\F)).
\end{equation}
\end{proposition}

\begin{proof}
Apply the bounded spectral sequence ($s=\infty$) of Proposition~\ref{prop:ss}
to $(J,X)$. For $1\le k\le 4$, ordered linearly independent $k$-tuples of
lines form a single conull open $J$-orbit. When $k<n$, the stabilizer $K_{k-1}$
of $([e_1],\ldots,[e_k])$ consists of block matrices
$\bigl(\begin{smallmatrix}D&*\\0&B\end{smallmatrix}\bigr)$ with $D$ diagonal
of size $k$ and $B\in\GL_{n-k}(\F)$ (subject to $\det(D)\det(B)=1$ when
$J=\SL_n(\F)$). Projection onto $B\in\GL_{n-k}(\F)$ is surjective with
solvable, hence amenable, kernel, so inflation identifies
$\Hb^*(K_{k-1})\cong\Hb^*(\GL_{n-k}(\F))$. When $k=n$ (which occurs only for
$n=4$ and $k=4$), the stabilizer $K_3$ is diagonal and hence amenable, so
$E_1^{3,1}=0$.

For $2\le k<n$, the transposition exchanging $[e_1]$ and $[e_2]$ and fixing
$[e_3],\ldots,[e_k]$ is represented by a matrix in $\SL_n(\F)\subset J$
acting trivially on the quotient block $\GL_{n-k}(\F)$ (with a sign
correction on the first line to preserve determinant one). By
Lemma~\ref{lem:naturality} and naturality of inflation, this transposition
acts trivially on $\Hb^*(K_{k-1})$, so its alternating summand vanishes. In
total degree four this leaves only $E_1^{0,4}\cong\Hb^4(\GL_{n-1}(\F))$ and
$E_1^{4,0}=C_\infty^4$. Since $E_\infty^{0,4}$ is a subspace of $E_1^{0,4}$
and $E_\infty^{4,0}$ is a subquotient of $C_\infty^4$, \eqref{bound} follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{general}]
We begin with the bounded side. For $n=2$, $\Hb^4(\SL_2(\F))=0$ by \cite{HO}
for $\F=\R$ and by \cite[Theorem~5]{BS} for $\F=\C$; passing to $\PGL_2(\F)$
and restricting to finite index (index two for $\R$, index one for $\C$) gives
$\Hb^4(\GL_2(\F))=0$ as well. For $n=3$, $\Hb^4(\SL_3(\F))=0$ by
Theorem~\ref{main} and Proposition~\ref{prop:sl3c}, and $\Hb^4(\GL_3(\F))=0$
because $\GL_3(\F)$ and $\SL_3(\F)$ share the projective quotient $\PGL_3(\F)$
with amenable kernels.

For $J=\GL_n(\F)$ with $n\ge4$, generic five-tuples of lines form a single
conull orbit (frames when $n=4$, independent lines when $n\ge5$) on which all
permutations are realized, so $C_\infty^4=0$. Starting from
$\Hb^4(\GL_3(\F))=0$, induction on $n$ via \eqref{bound} gives
$\Hb^4(\GL_n(\F))=0$ for all $n\ge3$.

For $J=\SL_n(\F)$ with $n\ge4$, the second term on the right-hand side of
\eqref{bound} therefore vanishes. The generic five-point orbit remains single
and conull when $n\ge5$ (by rescaling a basis vector) and when $n=4$,
$\F=\C$ (by fourth-root scalar normalization), so $C_\infty^4=0$ and hence
$\Hb^4(\SL_n(\F))=0$ in all those cases. For $\SL_4(\R)$, any ordered
projective frame admits vector representatives $v_1,\ldots,v_5\in\R^4$ with
$\sum_{i=1}^5 v_i=0$, unique up to a common nonzero scalar $\lambda$. Since
$\lambda^4>0$, the sign of $\det(v_1,v_2,v_3,v_4)$ is well defined, and any
two frames with the same sign are related by a positive-determinant linear
map that can be rescaled to determinant one; hence there are exactly two
conull orbits. Permuting the representatives acts on
$\R^5/\R(1,1,1,1,1)\cong\R^4$ by the standard representation of $S_5$, whose
determinant is the sign character, so every transposition swaps the two
orbits. Thus $\dim C_\infty^4=1$, and \eqref{bound} gives
\begin{equation}\label{slfour}
 \dim\Hb^4(\SL_4(\R))\le 1+\dim\Hb^4(\GL_3(\R))=1.
\end{equation}

On the ordinary side, van Est identifies $\Hc^*(\SL_n(\F))$ with the
cohomology of the compact dual, namely $\mathrm{SU}(n)$ for $\F=\C$ and
$\mathrm{SU}(n)/\SO(n)$ for $\F=\R$. With subscripts denoting degrees, these
rings are \cite{MT} (see also \cite[\S 5.3.1]{KRSsurj} in the real case)
\[
\begin{array}{ll}
 \Lambda(e_3,e_5,\ldots,e_{2n-1}) & \F=\C,\\[2pt]
 \Lambda(e_5,e_9,\ldots,e_{2n-1}) & \F=\R,\ n\text{ odd},\\[2pt]
 \Lambda(e_5,e_9,\ldots,e_{2n-3})\otimes\R[\varepsilon_n]/(\varepsilon_n^2)
   & \F=\R,\ n\text{ even},
\end{array}
\]
where $\varepsilon_n$ is the Euler class (and the exterior factor is empty
for $n=2$). In degree four these spaces vanish unless $\F=\R$ and $n=4$, in
which case $\varepsilon_4$ spans. Outside that case the comparison map is
therefore an isomorphism between zero spaces. For $\SL_4(\R)$, the Euler
class lies in the image of the comparison map \cite{Gromov,IT,BM}, so
$\Hb^4(\SL_4(\R))\to\Hc^4(\SL_4(\R))$ is a surjection onto a one-dimensional
space and hence an isomorphism by \eqref{slfour}. Geometrically, the single
real exception in degree four occurs precisely where frame orientation becomes
detectable.
\end{proof}

\begin{remark}\label{rem:sl4r}
Table~2 of \cite{Blatz} lists $\Hc^4(\SL_n(\R))=0$ for all $n\ge3$ and also
for the locally isomorphic group $\SO_0(3,3)$, but $n=4$ must be excepted.
This can be verified directly by hand: under
$\mathfrak{so}_4\cong\mathfrak{so}_3\oplus\mathfrak{so}_3$, the trace-free
symmetric $4\times4$ matrices decompose as $V\otimes W$, where $V$ and $W$
are the standard three-dimensional representations of the two factors. By the
skew Cauchy formula,
\[
 \Lambda^4(V\otimes W)=
 S_{(3,1)}V\otimes S_{(2,1,1)}W\ \oplus\ S_{(2,2)}V\otimes S_{(2,2)}W
 \ \oplus\ S_{(2,1,1)}V\otimes S_{(3,1)}W.
\]
Since $S_{(2,1,1)}V\cong V$ has no $\SO(3)$-invariants, the outer summands
contribute nothing, while $S_{(2,2)}V\cong\operatorname{Sym}^2 V$ has a
one-dimensional space of invariants, so the middle summand contributes one
dimension. The resulting class is the Euler class $\varepsilon_4$, because
its restriction to $\SL_2(\R)\times\SL_2(\R)$ is the nonzero product of the
two degree-two Euler classes.
\end{remark}

\appendix
\section{Independent check of the real stabilizers}\label{app:stabilizers}

The following van Est calculation replaces the Hochschild--Serre argument in
Lemma~\ref{lem:levi} for the real stabilizers $Q$ and $L$. For an almost
connected Lie group $J$ with maximal compact subgroup $K$, $\Hc^*(J)$ is
computed by the complex of $K$-invariant forms on $\mathfrak j/\mathfrak k$.

For $Q=\R^2\rtimes\GL_2(\R)$, take $K=\mathrm O(2)$ in the Levi factor. The
tangent module $\mathfrak q/\mathfrak k$ splits as $U\oplus S$, where $U$ is
the two-dimensional unipotent radical and $S$ is the space of symmetric
$2\times2$ matrices under orthogonal conjugation. The central element
$-I_2\in K$ negates $U$ and fixes $S$, so a $K$-invariant three-form can only
lie in $\Lambda^3 S^*$ or $\Lambda^2 U^*\otimes S^*$. A reflection negates
$\Lambda^3 S^*$, while $\Lambda^2 U^*$ transforms by the determinant
character of $\mathrm O(2)$. Since the rotation-fixed line of $S^*$ is fixed
by reflections, $S^*$ contains no copy of the determinant character, and
hence there is no $K$-invariant three-form; in particular $\Hc^3(Q)=0$.

For $L=\R^2\rtimes T$, take $K$ to be the finite group of diagonal sign
matrices of determinant one. The two diagonal tangent directions are
$K$-trivial, whereas the two radical directions transform by the distinct
nontrivial characters $s_1/s_3$ and $s_2/s_3$, whose product is also
nontrivial. In degree two, only the exterior square of the diagonal dual
survives as a $K$-invariant form; it is pulled back from $T$ and is nonzero
in cohomology by the semidirect splitting. This recovers the two real
stabilizer facts needed in the proof of Theorem~\ref{main}.

\end{document}